\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,tabularx}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Checkability-Free Adaptive Tightness Lower Bounds for Ciphertext-Policy and Key-Policy Attribute-Based Encryption},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Loss in pointwise security reductions for adaptive attribute-based encryption}
}
\newtheorem{lemma}{Lemma}
\newtheorem{theorem}[lemma]{Theorem}
\newcommand{\E}{\mathbb{E}}
\newcommand{\X}{\mathcal{X}}
\newcommand{\Y}{\mathcal{Y}}
\newcommand{\Sel}{\mathcal{S}}
\newcommand{\Bad}{\mathcal{B}}
\newcommand{\pbad}{p_{\mathrm{bad}}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\NC}{\mathsf{NC}^{1}}
\newcommand{\eprintref}[1]{\href{https://eprint.iacr.org/#1}{Cryptology ePrint Archive, #1}}
\newcolumntype{L}{>{\raggedright\arraybackslash}X}
\title{Checkability-Free Adaptive Tightness Lower Bounds for Ciphertext-Policy and Key-Policy Attribute-Based Encryption}
\author{Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}.} \and Peiwei Wu}
\date{2027-01-03}

\begin{document}
\maketitle

\begin{abstract}
The lower bounds of Lewko and Waters for prefix encryption and of Brakerski and Medina for attribute-based encryption use public checks to ensure that qualifying keys agree on decryption. Without such checks, a reduction's replies need not fit any one honest setup, yet even one-bit replies can be perfectly correlated through private state.

For adaptive ciphertext-policy and key-policy attribute-based encryption supporting our grid schedules, we prove a lower bound without assuming checkability. Each comparison machine receives a classical decision input and interacts with the caller in a single forward execution. Private response policies may grow, but the comparison is pointwise: the same polynomial-size list of machines and the same error bound must work for every terminal decision table, even an inefficient one. At the honest endpoints the observed setup suffices for fresh public encryption. With vanishing correctness and comparison errors, negligible distinguishing gaps for our caller-free tests rule out constant loss and every uniform bound $O(n^a Q^\alpha)$ for fixed $a$ and $\alpha<1/6$ across polynomial schedules. Here $n$ is the largest power of two not exceeding the security parameter.

The caller makes $Q$ key requests followed by a single challenge, but each key matches many possible challenges. We compare private and public predictions of an alternative key and use slices of the challenge table to recover all but one of its matching entries simultaneously. For a fixed bound of $n^c$ bits per observable reply, each positive integer specifies a polynomial schedule. The corresponding loss exponents $s/(3c+6s+1)$ approach $1/6$ from below, which does not establish $\Omega(Q^{1/6})$. These classical schedules use no decryption queries in adaptive CCA2. The qCCA2 consequence requires efficient conditional continuation on the same schedules.
\end{abstract}

\medskip
\noindent\begin{minipage}{\linewidth}
\small
\refstepcounter{table}\label{tab:comparison}
\centering
\textbf{Table~\thetable.} Comparison of hypotheses and conclusions.\par\smallskip
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}LL@{}}
\toprule
Work & Setting & Conclusion \\
\midrule
Lewko--Waters \cite{LewkoWaters}\newline 2013/068, Thm.~10
& Checkable prefix encryption; simple reductions from a hard decision problem
& Exponential decay in the common length and query bound, up to negligible terms. \\
\addlinespace[5pt]
Brakerski--Medina \cite{BrakerskiMedina}\newline 2023/952, Thm.~3.1
& Pairwise friendly, checkable ABE; black-box reductions may rewind
& Impossibility for a class of assumptions that includes interactive ones. \\
\addlinespace[5pt]
George Lu \cite{Lu}\newline 2026/3474, Thm.~7.7
& Adaptive lattice KP-ABE for $\NC$; at most one adversary run per reduction
& Positive result with a $4Q_{\mathrm{req}}|\Sigma|$ factor on the relevant PRF advantage. \\
\addlinespace[5pt]
This work\newline Theorems~\ref{thm:finite} and~\ref{thm:asymptotic}
& No checkability; forward pointwise comparisons for both CP- and KP-ABE
& No uniform $O(n^a Q^\alpha)$ loss for fixed $a$ and $\alpha<1/6$ under the stated hypotheses. \\
\bottomrule
\end{tabularx}
\end{minipage}
\clearpage

\section{Introduction}

In attribute-based encryption (ABE), a policy determines which credentials can decrypt a ciphertext. Adaptive security lets the caller choose the challenge after observing keys. A security proof often pays for this freedom through a loss that grows with the number $Q$ of key requests. Is such a loss necessary if the reduction can store a different private response strategy for every possible challenge, and the caller cannot check the consistency of those responses?

We study this question for a specific proof interface. A comparison machine receives a classical decision input, interacts with the caller once, and processes the caller's final bit. A fixed list of such machines must bound the honest advantage for \emph{every} terminal probability table on a legal request schedule. The machines need not answer consistently with any one honest setup. They can use a growing private log and arbitrary correlations, and can even reverse the meaning of the final bit. The restriction is on the guarantee: it holds pointwise, with the same machines and error, even for tables that are expensive to evaluate.

\paragraph{Why a single matching point is insufficient.}
Suppose the relation is equality on a universe of size $M>Q$. A machine stores an independent private fair bit $T_x$ for each point $x$. It returns $T_x$ both for a key request at $x$ and for a challenge there. Given any prefix not containing $x$, an alternative key at $x$ and a subsequent fresh challenge there have joint law uniform on $00,11$. Its total variation distance from the product law is $1/2$. This example needs only polynomial storage when $M$ is polynomial. Short individual responses alone cannot make the two branches independent.

\paragraph{Changing the relation.}
We give each key a grid label. A challenge selects one cell per row and asks whether the resulting tuple equals a target. A key matches one challenge for \emph{each} selector, yet the key request reveals neither the selector nor which matching challenge will matter. Rather than predict the whole private policy, we use the public transcript to predict one alternative key. Two obstacles arise.
\begin{enumerate}
\item A later record can bias the earlier requests. For each candidate record, the actual reply separates the private and public predictions into two sums, each centered for its own history. Only then do we maximize over records (Lemma~\ref{lem:later}).
\item Pairwise bounds miss constraints such as parity. Slices of the challenge table recover \emph{all} other matching entries at once. A chain rule then charges the residual information to a single key (Lemma~\ref{lem:slices}).
\end{enumerate}

\paragraph{Quantitative result.}
At fixed scheme dimensions let $n^c$ bound each encoded reply, where $n$ is within a factor of two of the security parameter. For every fixed positive integer $s$, we obtain a polynomial schedule with $Q=n^{3c+6s+1}$ and loss $L=\Omega(n^s)$ under the hypotheses of Theorem~\ref{thm:asymptotic}. Increasing $s$ changes the schedule, which is why the threshold in Table~\ref{tab:comparison} is strict. The finite inequality in Theorem~\ref{thm:finite} retains the actual gaps of the comparison tests and needs no hardness assumption.

\section{Related work and scope}\label{sec:related}

The comparisons here and in Table~\ref{tab:comparison} use the cited ePrint numbering where available. None of these results is a premise of our proofs.

\paragraph{Prior obstructions for ABE.}
Lewko and Waters~\cite[Theorem~10]{LewkoWaters} consider simple reductions from a hard decision problem to checkable prefix encryption. The reduction's advantage decays exponentially, up to negligible terms, in their parameter $q$, which bounds both string length and key queries. Their appendix realizes prefix encryption using key-policy ABE (KP-ABE) and notes the ciphertext-policy (CP-ABE) counterpart. Checkability ensures that validated qualifying keys agree on validated ciphertexts. We instead use correctness for fresh public encryption at the honest endpoints and bound dependence on arbitrary comparison replies statistically. We do not obtain their exponential conclusion.

Brakerski and Medina~\cite[Theorem~3.1]{BrakerskiMedina} assume pairwise friendliness and checkability: policies include threshold tests of pairwise independent hashes, and a public test of secret keys controls agreement on qualifying ciphertexts. Their black-box reductions may rewind the adversary and interact with an $r$-round challenger. They assume reductions for every polynomial query budget and use a budget growing faster than the sum of the attribute length and $r$. Our hypotheses and access model differ. We require the grid relation but no public tests, and a forward, single-execution comparison on classical decision inputs that holds for every terminal table. A local snapshot in a caller-free test does not let a reduction rewind its caller.

\paragraph{Reduction loss in other games.}
Coron's signature bounds~\cite{Coron} use a meta-reduction to test the reduction itself. Bader, Jager, Li and Sch\"age~\cite{BaderEtAl} study multi-user signatures and encryption with corruptions, note the extension to key encapsulation, and treat non-interactive key exchange (NIKE). We count queries within one setup, not users. Morgan and Pass~\cite{MorganPass} study linear preservation for fixed-parameter black-box reductions for unique signatures, allowing rewinding and bounded-round assumptions. Linear preservation bounds the loss by a fixed polynomial in the security parameter alone. Attema, Kastner, Kohl and van der Laan~\cite{AttemaEtAl} give a linear loss bound for unique signatures even under nested rewinding to non-interactive computational assumptions. Their NIKE corollary assumes perfect correctness, unique secret keys and uniform public keys. Neither uniqueness nor nested rewinding is part of our argument.

Kamath, Klein, Pietrzak and Walter~\cite{KamathEtAl} translate builder--pebbler bounds into adaptivity losses in graph-based games, including generalized selective decryption with key-committing oblivious reductions. Here the caller can sample all key labels independently of the replies. The difficulty is to control an alternative reply selected by a later challenge across overlapping qualification sets, rather than to construct an adaptive graph.

\paragraph{Adaptive constructions.}
Wee~\cite{Wee} uses reusable predicate encodings to obtain adaptive predicate encryption via dual systems. Chen, Gay and Wee~\cite{ChenGayWee} develop a prime-order framework under $k$-Lin. Kowalczyk and Wee~\cite{KowalczykWee} achieve compact, many-use adaptive ABE for $\NC$ with polynomial loss. Attrapadung and Tomida support unbounded dynamic compositions and large-universe CP/KP policies. Their unbounded KP entry in the full version~\cite[Table~6]{AttrapadungTomida} has loss $O(q_{\rm sk})2^{O(B)}$ for $q_{\rm sk}$ secret-key queries and formula depth $B$. Gong and Wee~\cite{GongWee} avoid exponential loss in the number of automaton states and support unbounded attribute reuse for branching programs. Dependence on states, reuse, or policy size is distinct from dependence on key requests. Riepel and Wee's FABEO~\cite{FABEO} establishes optimal security in a generic bilinear group model with random-oracle hashing, not a comparison to two fixed classical input laws as in~\eqref{eq:comparison}.

\paragraph{Lattice-based ABE.}
Lu~\cite{Lu} constructs adaptive KP-ABE for $\NC$ from plain learning with errors (LWE) and for general circuits from succinct LWE. Lemma~5.8 and Theorem~7.7 multiply each relevant somewhere-equivocal pseudorandom function (PRF) advantage by $4Q_{\mathrm{req}}|\Sigma|$. Here $Q_{\mathrm{req}}$ bounds function or key queries per phase. Each reduction runs its adversary at most once. With all $Q$ requests in one phase, this coefficient already grows linearly in the query bound for fixed alphabet. This is compatible with our strict sub-$1/6$ exclusion; we need not assume that every step of that proof fits our interface.

Nassar~\cite{Nassar} studies succinct adaptive ABE from witness encryption and LWE. In the December 2026 proof of Claim~6.8, steps 3--4, the reduction first receives the challenge attribute and two messages. It then constructs the circuit and sends it with those messages to the witness-encryption challenger. This interaction does not itself furnish a comparison on a preassigned classical decision input. The comparison concerns only the cited December text, not the January 2, 2027 revision.

\paragraph{Boundary cases.}
Chen and Wee~\cite{ChenWee} obtain almost-tight identity-based encryption (IBE) with loss independent of the number of key queries. The equality relation lacks our many matches per credential. Han, Liu, Wang and Gu~\cite{HanEtAl} obtain almost-tight multi-user encryption and signatures under adaptive corruption from LWE, with loss quadratic in the security parameter; corruption of users is not a full policy qualification game. Hanaoka et al.~\cite{HanaokaEtAl} improve adaptive IBE and verifiable random function reductions by refining the artificial abort analysis, retaining explicit query dependence. Goyal, Koppula and Rajasree~\cite{GoyalEtAl} construct adaptive hierarchical IBE from selective IBE. Such a construction addresses delegation along identities rather than the quantitative cost of the full CP/KP comparison considered here.

\section{A legal schedule for both policy directions}\label{sec:schedule}

The two policy directions differ in where the grid is stored, but they induce the same matches. Write $[u]=\{1,\ldots,u\}$. For integers $d,R\ge 2$, $k\ge 1$, let $\Sel\subseteq[d]^k$ be any nonempty selector family. The grids and ordinary challenges are indexed by
\[
 \Y=[R]^{k\times d},\qquad \X=\Sel\times[R]^k,\qquad
 m=|\Sel|,\qquad y_S=(y_{h,S_h})_{h=1}^k .
\]
For key label $(i,y)$, where $i\in[Q]$ and $y\in\Y$, and ordinary challenge $x=(S,a)\in\X$, the qualification relation is
\begin{equation}\label{eq:match}
                         y_S=a .
\end{equation}
The index keeps the requests distinct but is ignored in~\eqref{eq:match}. There is a spare challenge, rejected by every scheduled credential. In either orientation we use one setup, one authority, a fixed user and two distinct, public, equal-length messages $m_0,m_1$.

\paragraph{Ciphertext policy.}
The key attribute contains $(i,y)$. The ciphertext policy compares the selected cells with $a$, taking the conjunction of the $k$ equalities. The spare policy is false, for instance a conjunction of contradictory literals.

\paragraph{Key policy.}
The key policy stores $(i,y)$. The ciphertext attribute encodes a mode, $S,a$, and an extra index field. In ordinary mode the key policy evaluates
\[
 \bigwedge_{h=1}^{k}\ \bigvee_{j=1}^{d}
 \bigl([S_h=j]\wedge[a_h=y_{h,j}]\bigr).
\]
In a distinguishing mode it checks equality of the extra field with $i$, and in spare mode it rejects. Thus different indices can name distinct functions even if the grids coincide. The distinguishing mode is never required in the run.

Each equality to a constant is a conjunction of signed bits. Balanced binary gates give polynomial size and logarithmic depth. The policies need not decide membership in $\Sel$. For monotone formulas on attribute sets, each bit has two names. A scheduled set contains just the name for its value, and each signed literal becomes the corresponding name. A spare CP policy tests an unused name; a spare KP attribute set omits both the ordinary and distinguishing mode names. This dual-rail encoding has linear input overhead. We require these incidences only on the scheduled inputs, not on arbitrary malformed encodings.

\paragraph{Sampling and legality.}
The caller sends $(i,Y_i)$ at step $i$, with $Y_1,\ldots,Y_Q$ independent uniform grids. It then draws $X=(S,a)$ independently and uniformly in $\X$. If $\Bad=\{\exists j\le Q:(Y_j)_S=a\}$ occurs, the caller sends the spare instead and gives a fresh fair terminal bit. Otherwise it sends $X$ and applies its terminal decision rule after observing the answer. In particular, a collision does not disclose $X$. Given any fixed $X$, each grid qualifies independently with probability $R^{-k}$, so
\begin{equation}\label{eq:collision}
           \pbad=\Pr[\Bad]=1-(1-R^{-k})^Q\le Q/R^k .
\end{equation}
No actual request qualifies for the challenge sent. Keeping the spare branch rather than conditioning it away preserves the independent request law. This is a legal strategy in adaptive CCA2: it makes one challenge request, no subsequent key requests, and no decryption queries. A pointwise comparison for the full game must in particular work on this schedule if it covers these terminal rules.

\section{Comparison model and a test without a caller}\label{sec:model}

\subsection{The pointwise premise}

Honest endpoint $E_b$ issues keys, publicly encrypts $m_b$ with fresh coins, and returns the caller's final bit. Each comparison machine $R_j$, $1\le j\le N$, receives a classical input from one of two laws, numbered $0,1$. A machine under one law is an \emph{arm}; the endpoints are two additional arms. A machine may know the schedule distribution. It sees only the caller's successive requests and final bit, not its code, terminal table, or undisclosed random choices. It may retain its input, store old coins, use fresh coins, and base its response policy on the entire history. It may ignore, complement or otherwise process the final bit. After early termination we pad the run with dummy replies and keep the output fixed.

The interaction is forward and uses the caller once. \emph{Caller resets, rewinding, and repeated caller executions are excluded.} This restriction is different from saving a comparison machine's own classical state in a separate, caller-free test. In that test a local continuation shares the data already fixed at the snapshot and uses independent fresh coins thereafter. Section~\ref{sec:quantum} specifies the alternative conditional replay semantics, including the efficiency requirement for quantum workspaces.

The caller parses public setup, key replies and challenge replies into fixed public alphabets, using failure symbols for malformed or oversized data. Parsing does not validate consistency or bound what the machine retains privately. Write $P$ for the observed setup, $K_i$ for key reply $i$, and
\[
             V_i=(P,Y_1,K_1,\ldots,Y_{i-1},K_{i-1})
\]
for the public prefix. A parsed key reply occupies $\ell$ bits and a parsed challenge reply $z$ bits, \emph{including} the two potential output bits defined below and the necessary flags. Labels, indices and public messages are separate. A common parser suffices for all arms.

On success the parser preserves honestly generated public parameters losslessly. More generally, it suffices that the parsed honest encryption law given the full setup and history depend only on $P$, the challenge label $x$ and $b$, with fresh coins. This sufficiency condition is part of ``fresh public encryption.'' If setup parsing fails, the ordinary decoder always returns zero. On a merged setup class with neither sufficiency nor a constant decoder, only the arbitrary-endpoint bound of Theorem~\ref{thm:finite} applies.

An ordinary terminal table $A$ assigns a probability of returning one to each observed ordinary transcript, including the caller's labels. The spare rule stays fixed. Write $\Delta(A)$ for the difference in mean outputs of $E_1$ and $E_0$, in that order, and $d_j(A)$ for the corresponding difference for $R_j$ under laws one and zero. We assume $N\ge 1$ and a comparison of the form
\begin{equation}\label{eq:comparison}
        \Delta(A)\le \epsilon+L\max_{1\le j\le N}|d_j(A)|
                  \qquad\text{for every } A ,
\end{equation}
where $L,\epsilon\ge 0$ and the list of machines and parameters are fixed before varying $A$. The maximum already permits selecting the best listed machine separately for each table. A weighted premise with $\sum_j w_j |d_j(A)|$, $w_j\ge 0$, implies~\eqref{eq:comparison} for $L=\sum_j w_j$. Caller-independent errors may be included in $\epsilon$.

The table may be inefficient. Finite dyadic approximations suffice by continuity on the finite transcript space. A guarantee only for efficient terminal programs, or one with a different negligible error for each program, need not imply~\eqref{eq:comparison}. The same is true of a reduction that inspects the caller's code to choose its strategy.

\subsection{The closed test}\label{sec:closed}

The caller cannot ask for a key that qualifies for its challenge. A test running the machine locally can instead obtain such a key on a separate branch. For each machine this test uses one decision input, the schedule sampler and public decryption, with no external caller.
\begin{enumerate}
\item The test samples the grids, the ordinary challenge $X=(S,a)$ and an independent uniform index $I\in[Q]$. It issues the key requests in order, saving the local state immediately \emph{before} request $I$ and completing the actual list on the main branch.
\item From the saved state the test requests $(I,y)$, where $y$ is uniform subject to $y_S=a$: all unselected cells are independent and uniform. The machine produces one parsed credential $K_I(y)$ with fresh coins independent of the main continuation.
\item On the main branch the test sends the prescribed challenge. It supplies the fair spare bit on a collision and otherwise the indicator $D$ that the alternative credential decrypts the answer to $m_1$. The decoder uses only $P$, the public messages, the relevant labels and parsed replies, and fresh coins if needed. Any parsing failure in these data makes $D$ zero. The test returns the machine's output.
\end{enumerate}
The alternative request could itself be followed by the spare challenge. No external challenger is asked for a forbidden credential and ciphertext pair. Nor does the test evaluate any terminal table selected in the proof.

Write $t_j$ for the signed difference of the test means for $R_j$ and $g$ for the corresponding endpoint difference. Let $e_b$ upper-bound the joint probability on $E_b$ of an ordinary challenge and a matching decryption error, counting parsing failures as errors. Correctness for fixed qualifying labels and fresh public encryption, uniformly on the permitted prefixes, suffices by averaging. Spare contributions cancel; successful ordinary decryption returns $m_b$. Thus
\begin{equation}\label{eq:correctness}
                   g\ge 1-\pbad-e_1-e_0 .
\end{equation}
There is no division by the probability of avoiding a collision.

\subsection{Coupling the potential responses}

For the analysis we couple continuations of the full key path, one for each $x\in\X$. Let $Z_x$ contain the parsed ordinary challenge answer and the two potential output bits $O_x^0,O_x^1$ for final bits zero and one. If $x$ collides, $Z_x$ contains a dummy answer and both coordinates equal the output on the spare with a fair bit. One spare continuation serves all colliding $x$ since its output map cannot depend on the undisclosed $x$. Local continuation gives the vector $Z=(Z_x)_{x\in\X}$ a joint law, not necessarily a product law. The closed test computes only the requested output.

Let $H_i$ be the full private and public history just before request $i$, including the decision input and all randomness already fixed. These histories retain erased information so that they increase, but exclude the caller's undisclosed labels. Given $H_i$, the alternative fresh coins for fixed $y$ are independent of the rest of the run and of $Z$. In particular, the conditional law $\kappa_i(\cdot\mid V_i,y)$ of $K_i(y)$ given $V_i$ is the law of the actual $K_i$ given $V_i,Y_i=y$, since $Y_i$ is fresh and uniform.

Every $(S,a)$ has $R^{k(d-1)}$ completing grids. Drawing $X$ uniformly and then a uniform completion is therefore equivalent to drawing $S,y$ independently uniformly and setting $a=y_S$. These last two labels are independent of the all-key path. For fixed $I=i$, the test output has a $[0,1]$-valued conditional mean given by a common kernel of
\begin{equation}\label{eq:kernel}
                   (i,y,S,V_i,K_i(y),Z_{S,y_S}).
\end{equation}
Indeed the decoder selects one of the two output coordinates, which coincide on a collision. The kernel needs no further part of the later path. This encoding allows either sign of the dependence of output on the caller's bit.

The closed test samples one alternative key and one main challenge continuation. The full vector $Z$ and the records extracted from it need only exist jointly for the proof. The terminal rule $A_*$ constructed later sees only the ordinary transcript and uses a fixed public-path predictor, not the private history or the vector.

\section{Later information and two filtrations}\label{sec:later}

For laws $p,q$ write $\TV(p,q)=\tfrac12\sum_x|p(x)-q(x)|$, the maximum difference of expectations of functions into $[0,1]$. The notation $\TV(U;W\mid V)$ denotes the average over $V$ of the distance between the conditional joint law of $U,W$ and the product of their conditional marginals. Averages over fixed labels such as $\E_y$ are uniform. We use base-two entropy and write $\ln$ for natural logarithms.

\begin{lemma}[Later information]\label{lem:later}
Fix one arm. Let $B$ take at most $2^b$ values. It may depend on the entire run, private state and challenge continuations, provided the fresh coins of each alternative $K_i(y)$ are independent of $B$ conditional on $H_i$. Then
\begin{equation}\label{eq:later}
 \frac1Q\sum_{i=1}^Q\E_y\TV(K_i(y);B\mid V_i)
                 \le \sqrt{\frac{2(\ln 2)b}{Q}} .
\end{equation}
An independent design used to choose the string can be included in $B$ without charging its length, by fixing it first and bounding the remaining alphabet uniformly.
\end{lemma}

\begin{proof}
The difficulty is that a common record $B$ for all $i,y$ can depend on the very requests we average over. We first analyze each candidate value separately. An optional design $D$ is independent of the path and alternative randomness. Here $D$ denotes the design, not the decoder. We condition on $D$ throughout, with the same alphabet bound for every design. For every $i,y$ the fresh alternative coins must be independent of the selected record conditional on $H_i,D$.

For each $i,v,y$ a deterministic function $f_i(v,y,u,\beta)$ into $[0,1]$ attains the variation, oriented joint minus product: it indicates whether the joint conditional mass at $(u,\beta)$ exceeds the product mass. For a \emph{fixed} candidate $\beta$, let
\[
 X_i^\beta=f_i(V_i,Y_i,K_i,\beta),\qquad
 p_i^\beta=\E[X_i^\beta\mid H_i],\qquad
 q_i^\beta=\E[X_i^\beta\mid V_i].
\]
Both means integrate a fresh uniform request. The first uses the private state to generate its reply, whereas the second uses the posterior law $\kappa_i$. We claim the exact identity
\begin{equation}\label{eq:substitution}
 \sum_i\E_y\TV(K_i(y);B\mid V_i)
    =\E\Biggl[\sum_i(p_i^\beta-q_i^\beta)\bigg|_{\beta=B}\Biggr].
\end{equation}
The joint term averages $f_i(V_i,y,K_i(y),B)$ over an independent uniform label $y$. Given $H_i,B$, the fresh alternative coins have their original law. The average is thus $p_i^\beta$ evaluated at $\beta=B$. The product term draws a reply from the public predictor independently of $B$ given $V_i,y$, giving $q_i^\beta$ evaluated at $B$. The substitution comes \emph{after} computing both means: the actual $Y_i$ need not be uniform conditional on $B$.

For fixed $\beta$ the actual observation connects the two predictions:
\[
 \sum_i(p_i^\beta-q_i^\beta)
   =\sum_i(p_i^\beta-X_i^\beta)+\sum_i(X_i^\beta-q_i^\beta).
\]
The first sum has centered increments for the private filtration $(H_i)$, the second for the public filtration $(V_i)$. Each increment is measurable at the next history (include the completed key path at $Q+1$), with conditional range length at most one.

Both sums admit the same exponential estimate. For a centered variable of range length one, the logarithm of its moment generating function is bounded by $u^2/8$. Indeed, its second derivative is the variance under exponential reweighting, at most $1/4$ by comparison with the midpoint of the range. The function and its first derivative vanish at zero, so integration gives the bound. Iterating the conditional estimate for either sum $T_\beta$ gives $\E e^{uT_\beta}\le e^{Qu^2/8}$. For $u>0$, Jensen's inequality and the sum over possible $\beta$ give
\[
 \E\max_\beta T_\beta
 \le \frac1u\ln\sum_\beta\E e^{uT_\beta}
 \le \frac{b\ln 2}{u}+\frac{Qu}{8} .
\]
The infimum is $\sqrt{Qb\ln 2/2}$, including $b=0$ by a limit. A sum chosen at $B$ is no greater than the corresponding maximum. Adding the two bounds in~\eqref{eq:substitution} and dividing by $Q$ proves~\eqref{eq:later}. For a design independent of the path and alternative laws, conditioning on it leaves the marginal alternative law unchanged; averaging the conditional distances gives the distance with the design included.
\end{proof}

\section{Simultaneous compression of complementary responses}\label{sec:slices}

The table $Z$ has $mR^k$ entries. Its length in bits can exceed the number of requests, making Lemma~\ref{lem:later} ineffective. We instead record slices indexed by individual rows. For a positive integer $t$ the record length bound and the resulting cost are
\begin{equation}\label{eq:cost}
 b=(t-1)kmR^{k-1}z,\qquad
 u_* = \sqrt{\frac{2(\ln 2)b}{Q}}
      +\sqrt{\frac{\ln 2}{2}\left(\frac{\ell}{m}+\frac{z}{t}\right)} .
\end{equation}
The first term pays for a partial record of the table. The second pays for one credential and the residual dependence among matching entries.

\begin{lemma}[Overlapping matches]\label{lem:slices}
For any arm with the continuation law of Section~\ref{sec:model},
\begin{equation}\label{eq:overlap}
 \frac1Q\sum_{i=1}^Q\E_{y,S}\TV(K_i(y);Z_{S,y_S}\mid V_i)\le u_* .
\end{equation}
No private policy length occurs in this bound.
\end{lemma}

\begin{proof}
Each round must reveal the other matches simultaneously, even when different rows witness them. Let $U_1,\ldots,U_t$ be independent uniform design grids, independent of all preceding variables. Round $r$ records slices of the \emph{same} vector $Z$:
\begin{equation}\label{eq:slice}
 L_r=\bigl(Z_{T,c}:T\in\Sel,\ h\in[k],\ c_h=(U_r)_{h,T_h},\ c_{-h}\in[R]^{k-1}\bigr).
\end{equation}
Here $c_{-h}$ omits coordinate $h$; repetitions are harmless. With $D_r=(U_r,L_r)$ and $J$ independently uniform on $[t]$, the record up to but excluding the chosen round is $B=(J,D_1,\ldots,D_{J-1})$. Once $J$ and the earlier grids are fixed, the slices occupy at most $b$ bits, as required in the independent-design case of Lemma~\ref{lem:later}.

For fixed $y$, abbreviate $Z_T(y)=Z_{T,y_T}$ and let $Z_{-S}(y)$ contain these entries for \emph{all} $T\ne S$. We first show that for each $i,S$,
\begin{equation}\label{eq:residual}
              \E_y I(Z_S(y);Z_{-S}(y)\mid V_i,B)\le z/t .
\end{equation}
For fixed $S,a$, overwriting the $S$-selected cells of $U_r$ by $a$ gives a grid $y$ uniform subject to $y_S=a$. Every other selector $T$ has a row $h$ with $T_h\ne S_h$. Its selected cell there is unchanged, so $(y_T)_h=(U_r)_{h,T_h}$. Thus $L_r$ contains $Z_{T,y_T}$ for every such $T$ at once. Knowing $S,a,D_r$ recovers the entire complementary vector, even though the witnessing row can differ with $T$.

Write $W=(V_i,D_{<r})$. The grid $U_r$ is independent of $(W,Z)$. The chain rule and projection onto the recovered vector give
\begin{equation}\label{eq:projection}
 \begin{aligned}
 I(Z_{S,a};D_r\mid W)
    &= I(Z_{S,a};L_r\mid W,U_r)\\
    &\ge \E_{y:\,y_S=a} I(Z_{S,a};Z_{-S}(y)\mid W).
 \end{aligned}
\end{equation}
The projection is taken at fixed $U_r$. Only its index depends on this grid, so averaging gives the displayed law of the spliced $y$. On the right $y$ is fixed inside each mutual information. Summing the left side over $r$ gives $I(Z_{S,a};D_1,\ldots,D_t\mid V_i)\le H(Z_{S,a})\le z$. We divide by $t$ and average over $a$. Since $J$ is independent and uniform, the result is~\eqref{eq:residual}, with the same $B$ for every $S$.

For fixed $i,y$ and any ordering of $\Sel$, write $F=K_i(y)$ and $W'=(V_i,B)$. Adjoining the preceding entries $Z_{<S}(y)$ to $F$ gives
\[
 \begin{aligned}
 \sum_S I(F;Z_S(y)\mid W')
 &\le \sum_S I(Z_{<S}(y);Z_S(y)\mid W')\\
 &\quad+\sum_S I(F;Z_S(y)\mid W',Z_{<S}(y))\\
 &\le \sum_S I(Z_{-S}(y);Z_S(y)\mid W')+H(F\mid W').
 \end{aligned}
\]
By the chain rule the sum conditioned on preceding entries is the information between $F$ and the entire vector given $W'$. Thus it costs at most $\ell$ bits, not $m\ell$. Dividing by $m$ and using~\eqref{eq:residual}, we get
\begin{equation}\label{eq:keyinfo}
       \E_{y,S} I(K_i(y);Z_S(y)\mid V_i,B)\le \ell/m+z/t .
\end{equation}

To translate this information bound into variation, recall that $H(U\mid W)=\E[-\log_2\Pr(U\mid W)]$, evaluated at the sampled values, and $I(U;V\mid W)=H(U\mid W)-H(U\mid V,W)$. Telescoping gives the chain rule. Conditional information is the mean relative entropy $D_2(p\Vert q)=\sum_x p(x)\log_2(p(x)/q(x))$ of the conditional joint law relative to the conditional product. Concavity of the logarithm gives nonnegativity, hence the entropy bound by comparison with the uniform law. Factoring probabilities at a projection shows that the decrease in divergence is a mean conditional divergence. In particular, we can project to the event of maximal probability difference. Binary divergence in natural units, as a function of its first probability $p$, has second derivative $1/[p(1-p)]\ge 4$ and vanishes with its derivative at equality. Integration and endpoint limits give $\TV^2\le (\ln 2)D_2/2$.

For any $F,Z',V,B$ we also have
\begin{equation}\label{eq:triangle}
 \TV(F;Z'\mid V)\le \TV(F;B\mid V)+\TV(F;Z'\mid V,B).
\end{equation}
The intermediate law makes $F,Z'$ independent given $V,B$ with their conditional marginals unchanged. Replacing the law of $F$ by its marginal given $V$ alone and discarding $B$ gives the product law. The triangle inequality yields~\eqref{eq:triangle}. For~\eqref{eq:overlap}, Lemma~\ref{lem:later} bounds the first mean cost. The divergence inequality and concavity of the square root applied to~\eqref{eq:keyinfo} bound the second, giving~\eqref{eq:cost}.
\end{proof}

\section{One terminal table for all comparisons}\label{sec:finite}

The preceding estimates concern one arm at a time. The caller, however, does not know the arm. We need a single predictor that works under every path law.

\begin{samepage}
\begin{theorem}[Finite loss inequality]\label{thm:finite}
Let $\eta=\sqrt{\ln(2+2N)/(2Q)}$ and $\delta=\max_{j\le N}|t_j|$. For fresh public encryption at the two endpoints, every comparison~\eqref{eq:comparison} satisfies
\begin{equation}\label{eq:finite}
 \boxed{\quad 1-\pbad-e_1-e_0-2\eta
        \ \le\ \epsilon+L\bigl(\delta+2\eta+2u_*\bigr).\quad}
\end{equation}
The term $1-\pbad-e_1-e_0$ can be replaced by $g$. For a weighted premise replace $L(\delta+2\eta+2u_*)$ by $\sum_j w_j(|t_j|+2\eta+2u_*)$. For endpoints with arbitrary policies satisfying the same continuation and length conditions, the left side $g-2\eta-2u_*$ suffices.
\end{theorem}
\end{samepage}

\begin{proof}
Our predictor uses the equal mixture $\Pi$ of the $2+2N$ laws of the public path $(P,Y_1,K_1,\ldots,Y_Q,K_Q)$. Let $\pi_i(\cdot\mid V_i,y)$ be its next-key law given the prefix and request, arbitrary off support. For each arm $M$, the conditional request probabilities agree at every prefix and cancel from the path likelihood ratio. With $M_P,\Pi_P$ denoting the setup marginals, factorization gives
\begin{equation}\label{eq:mixture}
 \begin{aligned}
 &\sum_i \E_{V_i\sim M,y}
      D_2\bigl(\kappa_i(\cdot\mid V_i,y)\Vert\pi_i(\cdot\mid V_i,y)\bigr)\\
 &\qquad = D_2(M_{\mathrm{path}}\Vert\Pi)-D_2(M_P\Vert\Pi_P)
        \le \log_2(2+2N).
 \end{aligned}
\end{equation}
At each atom $\Pi$ dominates the arm's path mass divided by $2+2N$. The divergence bound and Jensen's inequality now give mean variation cost at most $\eta$ for using $\pi_i$ instead of $\kappa_i$, averaged over $i,V_i,y$ on this arm.

The terminal rule $A_*$ uses only the mixture and the transcript. On ordinary challenge $X=(S,a)$ it chooses $i$ uniformly and draws $y$ uniformly subject to $y_S=a$. It recovers $V_i$ from the transcript, samples a key from $\pi_i(\cdot\mid V_i,y)$ independently of other data given these arguments, and applies $D$ to the challenge with this key. The spare rule remains fair. Optimizing a separate table for each comparison would not justify the maximum in~\eqref{eq:comparison}.

On arm $M$ we first replace the alternative key in~\eqref{eq:kernel} by an independent sample from $\kappa_i$ given $V_i,y$. For fixed $i,y,S$ this costs at most the conditional variation in~\eqref{eq:overlap}, hence at most $u_*$ on average. Replacing this sample by one from $\pi_i$ costs at most $\eta$ by~\eqref{eq:mixture}. The resulting mean is that of the machine with $A_*$. Both estimates use uniform $y$: the collision branch is encoded inside $Z$, not removed by conditioning.

At an honest endpoint the first replacement has zero output cost. For fixed $i,y,S$, a collision for $(S,y_S)$ depends only on prefix labels and independent future labels. On successful setup parsing the ordinary encryption kernel uses only $P,(S,y_S),b$ and fresh coins, and a spare returns a fresh fair bit. Thus $Z_{S,y_S}$ and $K_i(y)$ are conditionally independent given such a $V_i$, even with stateful key issuance. On setup failure the ordinary decoder is constant and the spare ignores the key, so no independence claim is needed. Consequently
\[
      \Delta(A_*)\ge g-2\eta,\qquad
      |d_j(A_*)|\le |t_j|+2\eta+2u_* .
\]
Substitution in~\eqref{eq:comparison} and then~\eqref{eq:correctness} proves~\eqref{eq:finite}. Summing the individual bounds gives the weighted version. Paying the first cost on both endpoints gives the general variant.
\end{proof}

\subsection{A comparison that satisfies the premise}

A simple example shows that the premise is consistent. The toy input laws reveal the endpoint bit $b$. A machine guesses an ordinary challenge uniformly before the run and simulates $E_b$. It aborts with a failure credential and output zero on any key qualifying for its guess. It returns the caller bit only on an ordinary challenge equal to its guess, returning zero otherwise. For each ordinary run the correct guess survives with probability $1/|\X|$; spare contributions to the honest difference cancel. Thus $d(A)=\Delta(A)/|\X|$ for every table. When the main run could contribute, the alternative request in the closed test qualifies for the guess and receives a failure credential. Both closed means are zero. This is an algebraic example with loss $|\X|$, not a claim of decision hardness for the toy laws.

\subsection{Deterministic terminal tables}

The pointwise premise can instead quantify over all deterministic ordinary tables, keeping the random request sampler. If even the spare bit must be deterministic, we fix it to zero in the schedule, the test and the definition of $Z$ alike. The spare contributions still cancel.

Let $M_0=2+2N$ and $D_0=|\Y|=R^{kd}$. We round each ordinary entry of $A_*$ independently to a bit with the prescribed mean. On a fixed arm the mean output as a function of this random table is a sum of independent functions of the rounded bits plus a constant. The range length of a summand is at most the probability $p_v$ of reaching its transcript $v$, since the bit is supplied only at the end. Each transcript includes the first uniform grid, so $p_v\le 1/D_0$ and $\sum_v p_v^2\le 1/D_0$.

Scaling the exponential-moment estimate of Lemma~\ref{lem:later} by each range length and optimizing for both signs gives probability at most $2\exp(-2D_0\tau^2)$ that one arm's mean changes by more than $\tau$. For $\tau=\sqrt{\ln(4M_0)/(2D_0)}$, a union bound gives positive probability that every mean changes by at most $\tau$. For such a table in~\eqref{eq:comparison} each difference changes by at most $2\tau$, so~\eqref{eq:finite} holds with $\eta$ replaced by $\eta+\tau$. In the binary family below $D_0=2^{kn^2}$, making this correction negligible for polynomial $N$. Rounding does not make the table efficient.

\section{\texorpdfstring{F\kern.045em rom}{From} observable lengths to query loss}\label{sec:sizes}

\subsection{Order of the parameters}

For security parameter $\lambda$ let $n=2^{\lfloor\log_2\lambda\rfloor}$, so $n\le\lambda<2n$. The public input and formula bounds must be fixed \emph{before} the query exponent. For instance, with $d\le n^2$, $k\le(\log_2 n)^2$, cell widths up to $(\log_2 n)^2$ bits and $n$ bits for the request index, the grid uses at most $n^2(\log_2 n)^4$ bits. The balanced tests of Section~\ref{sec:schedule} fit in $n^3$ bits of padded input and $n^4$ formula gates for sufficiently large $n$, even with the mode checks and dual-rail encoding. A fixed sufficiently large multiple of $\log n$ suffices for depth. Unused padding is ignored.

For these dimensions fix an integer $c\ge 1$ such that eventually $\ell,z\le n^c$, including flags and potential output bits. We assume fixed polynomial bounds on honest key and ciphertext encodings independent of the query count, and support for all polynomial query schedules. If setup prescribes a smaller query cap or the observable lengths themselves grow with $Q$, the finite theorem must instead be applied with the actual restrictions. The choice of $c$ does not cap a comparison machine's private policy, state, or running-time exponent.

\begin{samepage}
\begin{theorem}[Strict query exponent]\label{thm:asymptotic}
Suppose either policy direction supports the schedules above and satisfies the fixed encoding bounds. For every fixed integer $s\ge 1$ there is a polynomial schedule with $Q=n^{3c+6s+1}$ on which any pointwise comparison with polynomial $N$, $e_0+e_1+\epsilon=o(1)$ and $\delta=o(n^{-s})$ has
\[
           L=\Omega(n^s)=\Omega(Q^{\beta_s}),\qquad
           \beta_s=\frac{s}{3c+6s+1}.
\]
Consequently, under these hypotheses across polynomial schedules, constant loss and every uniform bound $O(n^aQ^\alpha)$ with fixed $a$ and $\alpha<1/6$ are excluded. This is not an endpoint $\Omega(Q^{1/6})$ bound.
\end{theorem}
\end{samepage}

\subsection{A first family using entire row slices}

The saving in~\eqref{eq:slice} is already visible with all selectors. For a fixed integer $s\ge 1$ the first family has integer parameters
\begin{equation}\label{eq:firstfamily}
 \begin{aligned}
 k&=c+2s, & h&=2k+c+4s+2, & d&=n,\\
 R&=n^h, & m&=t=n^k, & Q&=n^{hk-2s} .
 \end{aligned}
\end{equation}
Eventually $k\le\log_2 n$, $h\log_2 n\le(\log_2 n)^2$ and $\lceil\log_2(Q+1)\rceil\le n$. All sampling ranges for the schedule and closed test are powers of two. For fixed $c,s$ these are polynomial-time samplers. Substitution in~\eqref{eq:collision} and~\eqref{eq:cost} gives, for polynomial $N$,
\begin{equation}\label{eq:firstestimates}
 \begin{aligned}
 \pbad&\le n^{-2s}, & \ell/m+z/t&\le 2n^{-2s},\\
 b/Q&\le k n^{2k+c+2s-h}=k n^{-2s-2}, & \eta&=o(n^{-s}).
 \end{aligned}
\end{equation}
Hence $u_*\le\sqrt{\ln 2}\,n^{-s}+\sqrt{2k\ln 2}\,n^{-s-1}$. The gap between $R^{k-1}$ entries per row slice and $R^k$ possible targets makes it possible for $Q$ to be large relative to the record but small relative to the reciprocal collision probability for one key. For a positive numerator, Theorem~\ref{thm:finite} yields
\begin{equation}\label{eq:ratio}
           L\ge \frac{1-\pbad-e_1-e_0-2\eta-\epsilon}
                        {\delta+2\eta+2u_*} .
\end{equation}
Under the error conditions of Theorem~\ref{thm:asymptotic}, this already gives $L=\Omega(n^s)$, but only the query exponent $s/(hk-2s)$. For general endpoints the same conclusion holds if $g$ stays bounded below by a positive constant, $\epsilon=o(1)$ and the closed gaps meet the same bound.

For a finite example, let $d=128$, $k=2$, $R=2^{60}$, $t=2^{16}$, $\ell=3$, $z=5$, $Q=R^2/1024$, $m=d^k$ and $N=1$. With $e_0=e_1=\epsilon=\delta=0$, using $\pbad\le 1/1024$ in~\eqref{eq:ratio} gives a lower bound of approximately $38.08$, in particular $L>32$. This illustrates the constants for small reply alphabets, not parameters for an encryption system.

\subsection{Binary grids and limited agreement}\label{sec:binary}

\begin{proof}[Proof of Theorem~\ref{thm:asymptotic}]
For $R=2$ we can replace entire row slices by Hamming balls if distinct selectors agree in at most $r$ rows. In place of~\eqref{eq:slice}, for each design grid $U_j$ and selector $T$ we record the entries $Z_{T,c}$ within Hamming distance $r$ of $(U_j)_T$ in the target coordinate $c$. Overwriting the cells of $S$ can change the tuple seen by $T\ne S$ only where $S$ and $T$ agree. Thus the record still recovers \emph{all} of $Z_{-S}(y)$ for the projection in~\eqref{eq:projection}. The rest of the proof of Lemma~\ref{lem:slices} is unchanged. In~\eqref{eq:cost} the new length bound is
\begin{equation}\label{eq:binarycost}
                   b=(t-1)mz\sum_{v=0}^r\binom{k}{v} .
\end{equation}
With the dimensions and $c$ already fixed, each fixed integer $s\ge 1$ specifies a schedule:
\begin{equation}\label{eq:binaryfamily}
 \begin{aligned}
 p&=c+2s, & r&=p-1, & d&=n^2,\\
 k&=(3c+8s+1)\log_2 n, & m&=t=n^p, & Q&=n^{3c+6s+1} .
 \end{aligned}
\end{equation}
Each coefficient vector $u\in\{0,\ldots,n-1\}^p$ gives a selector by ordinary integer evaluation:
\[
                S(u)_h=1+\sum_{j=0}^{p-1}u_j h^j,\qquad 1\le h\le k .
\]
For fixed $c,s$, $1+np k^{p-1}\le n^2$ eventually, so the coordinates lie in $[d]$. Two distinct coefficient vectors give a nonzero difference polynomial of degree at most $p-1$. Each distinct root removes a linear factor by division, so there are at most $p-1$ agreements. Eventually $k>p-1$, making the map injective. Independent uniform coefficients therefore give a uniform selector from a family of size $m=n^p$ without listing it.

The binary grid has $O(n^2\log n)$ bits for this fixed family. Eventually $k\le(\log_2 n)^2$ and the index needs only $\lceil\log_2(Q+1)\rceil\le n$ bits. Thus the preselected bounds still work, and coefficients, cells, targets and indices for the test are sampled with polynomially many fair bits. The Hamming volume in~\eqref{eq:binarycost} is at most $(1+k)^r$: encode each subset by its increasing list of indices padded with zeros to length $r$. Consequently
\[
 \begin{aligned}
 \pbad &\le Q/2^k=n^{-2s}, & \ell/m+z/t&\le 2n^{-2s},\\
 b/Q &\le n^{2p+c-(3c+6s+1)}(1+k)^r
       =n^{-2s-1}(1+k)^r, & \eta&=o(n^{-s}).
 \end{aligned}
\]
Since $r$ is fixed before taking the limit, $(1+k)^r=o(n)$ and $b/Q=o(n^{-2s})$. We get $u_*=O(n^{-s})$. The numerator in~\eqref{eq:ratio} tends to one and the denominator is $O(n^{-s})$, giving $L=\Omega(n^s)=\Omega(Q^{\beta_s})$.

Finally,
\[
         \frac16-\beta_s=\frac{3c+1}{6(3c+6s+1)}>0,
         \qquad \beta_s\uparrow\frac16 .
\]
For any fixed $a$ and $\alpha<1/6$, there is therefore an integer $s\ge1$ with
\[
                    (1-6\alpha)s>a+(3c+1)\alpha .
\]
Then $a+(3c+6s+1)\alpha<s$, hence $n^aQ^\alpha=o(n^s)$ on this schedule. This contradicts any such uniform bound. We choose $s$ once, not as a function of $n$. The argument neither yields $\Omega(Q^{1/6})$ nor identifies an optimal exponent at each query count.
\end{proof}

\section{Computational hypotheses and quantum scope}\label{sec:scope}

\subsection{Decision inputs and uniformity}

Theorem~\ref{thm:finite} is an inequality about distributions. Turning it into a computational statement requires small gaps for the particular caller-free tests of Section~\ref{sec:closed}. A polynomial-time classical comparison with copyable state gives a polynomial-time test on every fixed polynomial schedule used here. The test runs the main path, computes one alternative reply and finishes one challenge. It uses neither the table $A_*$ nor the response vector, design grids or records of the analysis.

For example, in a plain LWE comparison the two classical input laws are noisy linear samples with uniform rows, a common secret and the prescribed independent errors, versus uniform pairs at the proposed parameters. Indistinguishability for the test's computation model implies a negligible closed gap for a single efficient comparison. No estimate about the noise or modulus enters the information inequalities. More generally one may assume a direct bound on the maximum closed gap $\delta$.

When $N$ grows, the index attaining the largest gap may change, so negligibility at each fixed index does not suffice. Suppose a uniform polynomial-time algorithm given the security parameter generates the polynomial-size list and its closed tests. A common polynomial clock must cover the complete experiments, including sampling, parsing and decoding, and every index must use the same two efficiently samplable input laws. Uniform decision security then suffices.

Indeed, if $\delta\ge n^{-v}$ infinitely often for a fixed positive integer $v$, an accuracy of $\rho=n^{-v}/8$ suffices to select and orient a test. We estimate both means of each closed test on independent locally generated samples, using
\[
              M=\left\lceil\frac{\lceil\log_2(4N/\rho)\rceil}{2\rho^2}\right\rceil
\]
trials per mean. By the exponential-moment estimate of Lemma~\ref{lem:later}, each mean has probability at most $2\exp(-2M\rho^2)$ of an error exceeding $\rho$. A union bound gives simultaneous success except with probability at most $\rho$. Before using the supplied input, we select the largest estimated absolute gap and orient its sign. On success the signed gap is at least $\delta-4\rho$, and on failure at least $-1$. The resulting single uniform test has gap at least $\delta-6\rho$ on the indicated subsequence, contradicting the assumption. The estimation samples are private simulation coins; the test uses only one supplied decision input. Negligible sampling errors accumulate at most additively by successive replacement.

For other list conventions one needs a uniform maximum bound, suitable security against advice selecting the index, or a single efficient mixture when it directly supplies~\eqref{eq:comparison}. Polynomial list size alone is not a substitute for this step.

\subsection{Classical observations and conditional qCCA2}\label{sec:quantum}

A qCCA2 game with classical key and challenge interfaces admits the same decryption-free strategy. The ability to answer coherent decryption queries elsewhere does not settle whether a comparison on this strategy has the required continuation property. Two distinct issues arise.

\paragraph{Existence of an abstract law.}
A quantum process with classical observations induces conditional distributions of its public replies. The increasing histories $H_i$ include the decision input, classical history and any chosen retained classical records. Future labels are fresh. Sampling successive conditional kernels reproduces the observed path law. In this probability model the alternative reply at $H_i,y$ can be an independent conditional draw. For each challenge we sample its reply and couple the two potential output bits using their respective laws conditional on that reply and history. This preserves the observed single-branch laws. Lemmas~\ref{lem:later} and~\ref{lem:slices} apply to these classical variables without claiming a joint physical measurement or a copy of an unknown quantum state.

\paragraph{Efficient implementation.}
To invoke computational indistinguishability one must efficiently realize the needed joint experiment, or its output law, in the assumed model. A classical snapshot suffices, as does an independent sampler from the required conditional reply law that leaves the main continuation undisturbed. If the implementation incurs total variation error $\gamma_b$ on input law $b$, the implemented gap $\widehat t$ satisfies
\[
                        |t|\le |\widehat t|+\gamma_0+\gamma_1 .
\]
The same bound holds for absolute errors of the output means alone. The maximum of these adjusted bounds must meet the hypothesis on $\delta$. No efficient joint sampler of all the $Z_x$ is required.

\paragraph{A sufficient replay criterion.}
Fix the decision input, exogenous replayable classical randomness and request prefix. Together with these data, the normalized history must be the full conditioning record $H_i$ for the alternative kernel. It includes the parsed public history and every additional retained record used by that kernel. Suppose at most $W$ such histories are possible at each relevant boundary and independent runs with the fixed data are efficient. The test leaves the main run untouched and locally restarts the \emph{comparison machine} with the fixed data until the first exact history match or the trial limit. On a match it sends the alternative label. Conditional on success at the observed history, this gives the required independent conditional law. All requests are generated locally, with no access to an external caller.

If the possible histories have probabilities $p_v$, the average failure probability after $T$ tries is
\[
                 \sum_{v:p_v>0}p_v(1-p_v)^T\le\frac{W}{T+1} .
\]
Indeed $(T+1)p(1-p)^T\le1$ bounds the probability of exactly one success in $T+1$ trials. The main history has weights $p_v$ because the request list is independent of replies. Averaging over the fixed data and snapshot index preserves the bound without a lower bound on each nonzero $p_v$. On failure the test uses a dummy alternative. For polynomial $W$, taking $T=\lceil Wn^{s+1}\rceil$ yields error $o(n^{-s})$ at fixed $s$. This suffices for some persistent quantum workspaces. For arbitrary quantum memory an efficient conditional continuation need not be available, and only the inequality with the abstract closed gap remains justified.

\section{Interpretation and finite verification}

The two information costs concern a short record selected in hindsight and the information in one observable reply after revealing that record. Neither measures the size of the private strategy. The result restricts pointwise security proofs, not the security of encryption itself. It leaves open code-dependent proofs and guarantees limited to efficient terminal tables. Rewinding or running the caller more than once also falls outside the comparison model.

The accompanying \texttt{verify.py} runs eleven deterministic finite checks. They enumerate CP/KP incidences and completions, simultaneous slice recovery, the two centered sums, rank entropies of correlated linear forms, and conditional variation. A four-arm fixture checks the common predictor, all ordinary output maps, and a fixed fair spare output for every hidden ordinary choice. The remaining checks cover the point relation, public dimensions and the numerical separation, binary selector agreement and exponents, deterministic rounding, and truncated replay. The program uses exact rational weights and integer ranks, with floating-point comparisons for logarithms and moment estimates. These examples neither prove the asymptotic theorem nor test a cryptographic assumption.

In the equality example a single private bit links a key to its only match. On the grid the same key has many matches. Once the slices account for their mutual dependence, the information in that one key must be shared among them.

\subsection*{Formalization}
The companion Lean 4 archive \texttt{CheckabilityFreeABECCA2LowerBound} formalizes the four numbered finite-model results of this paper (Lemmas~\ref{lem:later} and~\ref{lem:slices} and Theorems~\ref{thm:finite} and~\ref{thm:asymptotic}) together with the supporting interface, amplification, and replay lemmas under a single exported root theorem. Its \texttt{SCOPE.md} maps each statement to the corresponding Lean declarations and delineates the finite-model boundaries separately from the finite examples in \texttt{verify.py}.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, Lean 4 formalization, verification scripting, and manuscript preparation.


\small
\begin{thebibliography}{19}
\raggedright
\uchyph=0
\setlength{\parsep}{0pt}
\setlength{\itemsep}{3pt plus 1pt minus 1pt}

\bibitem{LewkoWaters}
Allison Lewko and Brent Waters.
Why Proving HIBE Systems Secure is Difficult.
EUROCRYPT 2014, Theorem~1. \eprintref{2013/068}, Theorem~10.

\bibitem{BrakerskiMedina}
Zvika Brakerski and Stav Medina.
Limits on Adaptive Security for Attribute-Based Encryption.
TCC 2024, Theorem~31. \eprintref{2023/952}, Theorem~3.1.

\bibitem{Lu}
George Lu.
Adaptively Secure Attribute-Based Encryption for $\NC$ and General Circuits from Lattices.
\eprintref{2026/3474}.

\bibitem{Coron}
Jean-S\'ebastien Coron.
\href{https://doi.org/10.1007/3-540-46035-7_18}{Optimal Security Proofs for PSS and Other Signature Schemes}.
In \emph{Advances in Cryptology -- EUROCRYPT 2002}, LNCS 2332, pp.~272--287.

\bibitem{BaderEtAl}
Christoph Bader, Tibor Jager, Yong Li and Sven Sch\"age.
On the Impossibility of Tight Cryptographic Reductions.
EUROCRYPT 2016. \eprintref{2015/374}.

\bibitem{MorganPass}
Andrew Morgan and Rafael Pass.
On the Security Loss of Unique Signatures.
TCC 2018. \eprintref{2018/905}.

\bibitem{AttemaEtAl}
Thomas Attema, Julia Kastner, Lisa Kohl and Joost van der Laan.
Optimal Lower Bounds for the Security Loss of Rewinding Reductions.
\eprintref{2026/3584}.

\bibitem{KamathEtAl}
Chethan Kamath, Karen Klein, Krzysztof Pietrzak and Michael Walter.
The Cost of Adaptivity in Security Games on Graphs.
TCC 2021. \eprintref{2021/059}.

\bibitem{Wee}
Hoeteck Wee.
Dual System Encryption via Predicate Encodings.
TCC 2014. \eprintref{2015/273}.

\bibitem{ChenGayWee}
Jie Chen, Romain Gay and Hoeteck Wee.
Improved Dual System ABE in Prime-Order Groups via Predicate Encodings.
EUROCRYPT 2015. \eprintref{2015/409}.

\bibitem{KowalczykWee}
Lucas Kowalczyk and Hoeteck Wee.
Compact Adaptively Secure ABE for $\NC$ from $k$-Lin.
EUROCRYPT 2019. \eprintref{2019/224}.

\bibitem{AttrapadungTomida}
Nuttapong Attrapadung and Junichi Tomida.
Unbounded Dynamic Predicate Compositions in ABE from Standard Assumptions.
ASIACRYPT 2020. \eprintref{2020/231}.

\bibitem{GongWee}
Junqing Gong and Hoeteck Wee.
Adaptively Secure ABE for DFA from $k$-Lin and More.
EUROCRYPT 2020. \eprintref{2020/194}.

\bibitem{FABEO}
Doreen Riepel and Hoeteck Wee.
FABEO: Fast Attribute-Based Encryption with Optimal Security.
ACM CCS 2022. \eprintref{2022/1415}.

\bibitem{Nassar}
Shafik Nassar.
Succinct and Adaptive Attribute-Based Encryption for Circuits from Learning with Errors and Witness Encryption.
\eprintref{2026/3555}.
\href{https://opencryptology.org/2026/3555/versions/20261224T192120Z.pdf}{December 2026 version}, Claim~6.8.

\bibitem{ChenWee}
Jie Chen and Hoeteck Wee.
Fully, (Almost) Tightly Secure IBE from Standard Assumptions.
\eprintref{2013/803}. Conference version: Fully, (Almost) Tightly Secure IBE and Dual System Groups, CRYPTO 2013.

\bibitem{HanEtAl}
Shuai Han, Shengli Liu, Zhedong Wang and Dawu Gu.
Almost Tight Multi-User Security under Adaptive Corruptions from LWE in the Standard Model.
CRYPTO 2023. \eprintref{2023/1230}.

\bibitem{HanaokaEtAl}
Goichiro Hanaoka, Shuichi Katsumata, Kei Kimura, Kaoru Takemure and Shota Yamada.
Tighter Adaptive IBEs and VRFs: Revisiting Waters' Artificial Abort.
TCC 2024. \eprintref{2024/1481}.

\bibitem{GoyalEtAl}
Rishab Goyal, Venkata Koppula and Mahesh Sreekumar Rajasree.
A Note on Adaptive Security in Hierarchical Identity-Based Encryption.
CRYPTO 2025. \eprintref{2025/291}.
\end{thebibliography}
\end{document}